\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,needspace}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\frc}{\mathfrak c}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Spin}{Spin}

\hypersetup{pdftitle={Classification of Finite Linear Quotients Admitting Projective Symplectic Resolutions}}
\title{\vspace{-1em}\bfseries Classification of Finite Linear Quotients Admitting Projective Symplectic Resolutions}
\author{Dongzhe Zheng}\date{}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\begin{document}
\maketitle
\vspace{-1.55em}
\begin{abstract}
We classify finite linear quotients admitting a projective symplectic resolution. Up to products and smooth factors, the possibilities are the symmetric products of Kleinian surfaces, the quotient for the complex reflection group $G_4$ acting on its reflection representation and its dual, and the four-dimensional quotient by the central product of the quaternion and dihedral groups of order eight. The reductions of Bellamy, Schmitt and Thiel and the correction to Cohen's classification leave 42 groups in dimension four. For 36 groups we exhibit an obstruction on a Poisson deformation of a quotient by a normal subgroup. For the other six we derive inequalities for the numbers of quartic and sextic invariants from the fixed loci of scalar dilation on a putative resolution.
\end{abstract}

\section{The classification}\label{intro}
The minimal resolution of a Kleinian surface $\C^2/K$, for a finite subgroup $K\subset\SL_2(\C)$, carries a symplectic form extending the form on the smooth locus. The form extends regularly to every resolution by a theorem of Beauville \cite{Beauville}, but the extension may degenerate. We determine the quotients that admit a projective resolution on which it is nondegenerate.

Let $V$ be a complex symplectic vector space and $G\subset\Sp(V)$ a finite subgroup. A \emph{projective symplectic resolution} of $V/G$ is a projective birational morphism from a smooth variety on which the form descending from $V$ extends to a nondegenerate regular two-form. Projectivity refers to the morphism. In 2000 Verbitsky \cite{Ver} proved that the existence of such a resolution forces $G$ to be generated by \emph{symplectic reflections}, the elements $s$ with $\operatorname{rank}(1-s)=2$. Cohen's classification of finite quaternionic reflection groups \cite{Cohen} thus gives a list of candidates.

The surface construction generalizes to products of planes, since the quotient of $(\C^2)^n$ by the wreath product $K\wr S_n=K^n\rtimes S_n$ is the symmetric product of $\C^2/K$. The Hilbert scheme of $n$ points on the minimal resolution maps to this quotient by the Hilbert--Chow morphism followed by contraction. Two exceptional quotients in dimension four also admit resolutions, by work of Lehn--Sorger \cite{LS} and Bellamy--Schedler \cite{order32}. We prove that these examples exhaust the list.

\begin{thm}\label{classification}
The quotient $V/G$ admits a projective symplectic resolution if and only if, after splitting off the fixed subspace $V^G$, the symplectic representation is a product of the following pairs, with each group acting on its own summand.
\begin{enumerate}
\item $K\wr S_n$ on $(\C^2)^n$, for $1\ne K\subset\SL_2(\C)$ finite and $n\ge1$. For $K=1$ take $S_n$ on its reflection representation and the dual, $n\ge2$.
\item The Shephard--Todd group $G_4$ on its two-dimensional reflection representation and the dual.
\item $Q_8\times_{\{\pm1\}}D_8$ on the tensor product of the faithful two-dimensional representations. Here $Q_8$ is quaternionic and $D_8$ is dihedral of order eight. The two central involutions are identified.
\end{enumerate}
The empty product is allowed.
\end{thm}

For $K=1$ the sum of the points splits off the smooth translation factor in the Hilbert scheme construction. The last quotient has 81 projective symplectic resolutions \cite{DW}. Its description by hyperpolygon spaces \cite{BCRSW} will also give a local obstruction for three larger groups.

\subsection{Arbitrary linear quotients}
The theorem also classifies linear quotients whose smooth loci admit
\emph{some} symplectic form extending symplectically to a projective
resolution. To see this, let a finite group $\widetilde{\Gamma}$ act faithfully on a
complex vector space $U$. Let $R\triangleleft \widetilde{\Gamma}$ be generated by the
pseudoreflections, the elements fixing a hyperplane pointwise and
distinct from the identity. By the Chevalley--Shephard--Todd theorem
\cite{Chevalley}, $A=\C[U]^R$ is a polynomial algebra. Write
$\mathfrak m=A_{>0}$ for its homogeneous maximal ideal. A graded
$\widetilde{\Gamma}/R$-equivariant section of $\mathfrak m\to\mathfrak m/\mathfrak m^2$
exists by averaging. Its image generates $A$ by induction on degree.
Since $\dim(\mathfrak m/\mathfrak m^2)=\dim U$, these generators are
algebraically independent. Thus $U/R$ is equivariantly isomorphic to
the vector space $V=(\mathfrak m/\mathfrak m^2)^*$, with a faithful
linear action of $G=\widetilde{\Gamma}/R$.

Every nonidentity element of an inertia group of a prime divisor in $U$
is a pseudoreflection, hence lies in $R$. Ramification indices multiply
in the tower, so $V\to U/\widetilde{\Gamma}$ is unramified in codimension one.
Consequently the free locus of $G$ in $V$ has complement of
codimension at least two. Pull the given symplectic form back to
this free locus. Its coefficients extend regularly to $V$, and the
top exterior power has no zero, since a nonempty zero divisor would
meet the free locus. The value at the origin therefore defines a
$G$-invariant constant symplectic form on $V$.

The two volume forms on $V$ differ by a nonzero constant, since the
only units in $\C[V]$ are constants. By Beauville's extension theorem
\cite{Beauville} the descended constant two-form extends regularly to
the given resolution. Its top exterior power is the same constant
multiple of the original volume form there, by equality on a dense
open set. Hence the resolution is symplectic for the constant form
as well, and Theorem~\ref{classification} applies to $(V,G)$.

\subsection{From reflection groups to 42 fourfolds}
Suppose that $V/G$ admits a projective symplectic resolution. An invariant symplectic subspace splits off orthogonally. A reflection acts on just one summand since every nontrivial symplectic summand of its moving space has even dimension. Hence the action splits as a product. Products of resolutions give the forward construction. Conversely, restriction over a general smooth point in the other factors gives a resolution of each factor, by generic smoothness and the product symplectic form on the dense open set. The functions pulled back from local coordinates on the smooth factors have invertible Poisson matrix, so that their common level set is symplectic.

We may therefore assume that $V$ has no proper nonzero symplectic summand preserved by $G$. If $V$ is reducible as a complex representation, it is the sum of an irreducible reflection representation and its dual. In this case the Calogero--Moser criterion of Etingof--Ginzburg and Ginzburg--Kaledin \cite{EG,GK}, with the singularity results of Gordon and Bellamy \cite{Gordon,singular}, gives the classification, together with the constructions above. In the complex irreducible case, Bellamy--Schedler and Yamagishi \cite{BS,Yamagishi} settled the groups preserving a nontrivial system of symplectic summands up to permutation. We recall the rest of the reduction to specify precisely the list to which our obstructions apply.

Bellamy, Schmitt and Thiel \cite[Tables 1 and 6]{BST} reduced the question in 2020 to 39 groups of the form $E(-)$ and nine complex primitive groups. In 2021 they excluded three of the latter in dimensions six, eight and ten \cite[Theorem 6.1 and Remark 6.2]{parabolic}. Their argument finds a point stabilizer whose transverse quotient has no symplectic resolution. The remaining quotients all have dimension four. At a nonzero vector the fixed space of its stabilizer is symplectic of dimension at least two. Thus the only singular transverse quotients there are Kleinian surfaces. To use the same idea in dimension four one has to find a stabilizer elsewhere.

Taylor \cite[Theorem 7.9]{Taylor} showed that the groups attached to $G_{12},G_{13},G_{22}$ in the first list are imprimitive. They are therefore among the groups already excluded, as explained by Thiel \cite[Table 2 and Remark 4.1]{Thiel}. The additional imprimitive family in the corrected classification is excluded by the end-component argument of \cite[Remark 4.1]{Thiel}. The first list loses the three imprimitive groups and the second loses the three groups in higher dimension, so $36+6=42$ groups remain. We use the notation of \cite{BST}. The two primitive rows are indexed by group order.

\begin{center}\small
\begin{tabular}{@{}lp{77mm}r@{}}
\toprule
Family & Values of $d$ or orders & Number\\\midrule
$E(\mu_d T)$ & $6,12$ & 2\\
$E(\mu_d O)$ & $8,12,16,24,48,72,96$ & 7\\
$E(\mu_d I)$ & $6,10,12,20,24,30,36,40,48,60,72,80,84,$\newline $90,96,100,108,120,132,140,144,150,180,240$ & 24\\
$E(OT_d)$ & $4,6,12$ & 3\\
Primitive, first series & $120,720,1440$ & 3\\
Primitive, second series & $320,1920,3840$ & 3\\
\bottomrule
\end{tabular}
\end{center}

For the first four rows we deform the quotient by a normal subgroup and only then take the residual quotient. The deformation by a dihedral group has points with cyclic stabilizer that detect 27 cases. For the remaining nine we change normal subgroup. Two invariant polynomials of equal degree then give a smooth point with the required stabilizer in six cases. In the last three the point we use is singular and the residual action there is free. The obstruction is the persistence of this singularity on a terminalization.

For the last two rows the invariant ring itself gives an obstruction. Scalar dilation on a resolution would fix a surface whose contribution to the Hilbert series constrains the number of invariants in degrees four and six. These constraints exclude all six primitive groups. Section~\ref{pentagon} gives a second proof for the last three groups using a regular pentagon.

\paragraph{Notation.}
Throughout, $V$ is symplectic, $G\subset\Sp(V)$ is finite and
$N\triangleleft G$. We denote the Poisson deformation with reflection
parameter $c$ by $X_c(G)$ and write $\Irr N$ for the simple complex
$N$-modules up to isomorphism. The group $\mu_d$ consists of the
$d$th roots of unity. The dihedral group $D(d)$ has order $2d$.
In the four-dimensional cases $r$ counts conjugacy classes of
symplectic reflections and $h_j$ counts invariants of degree $2j$.

\section{Local tests for a normal subgroup}\label{local}
For a finite symplectic group $G$ let $H_{t,c}(G)$ be its symplectic reflection algebra on $V$, with scalar parameter $t$ and class function $c$ on the reflections. Thus the commutators of linear generators are the ambient symplectic form times $t$ plus the sum, weighted by $c_s s$, of its restrictions to the moving planes, extended by zero on the fixed spaces. We absorb the normalization of each reflection term into its parameter. Write $e_G=|G|^{-1}\sum_{g\in G}g$ and
\[
 X_c(G)=\Spec e_G H_{0,c}(G)e_G.
\]
This commutative spherical algebra has its standard Poisson structure \cite{EG}. In particular $X_0(G)=V/G$.

\begin{lem}\label{deform}
If $V/G$ has a projective symplectic resolution, so does every $X_c(G)$. For a normal subgroup $N\triangleleft G$ and parameters supported on $N$, there is a Poisson isomorphism
\[
       X_c(G)\simeq X_{c|_N}(N)/(G/N).
\]
\end{lem}
\begin{proof}
The Calogero--Moser family is the pullback of the universal affine Poisson deformation by the quotient of its parameter space by the Namikawa Weyl group \cite[Theorem 1.4 and Corollary 1.6]{Bellamy}. The universal deformation of the projective resolution maps projectively to this pullback. Its fibres are smooth by local triviality \cite[Theorem 5.5]{Nam} and carry the relative symplectic form. The fibre maps are birational, as in \cite[\S1]{Nam2}. We give the argument for birationality also for terminalizations in Section~\ref{terminal}.

For the quotient identity, the Poincar\'e--Birkhoff--Witt theorem identifies the algebra for $G$ with the crossed product of the algebra for $N$ by the cosets. The relations of the linear generators involve only $N$, so products of coset representatives introduce just the usual $N$-valued cocycle. After taking the $e_N$ corner the cocycle from the choice of coset representatives acts as the identity. Taking the averaging corner for $G/N$ now gives the invariant algebra. The same corner calculation before setting $t=0$ respects the first-order commutator defining the bracket.
\end{proof}

\begin{prop}[Local tests]\label{localtests}
Suppose that $V/G$ admits a projective symplectic resolution.
Let $N\triangleleft G$ and let $c$ be a $G$-invariant parameter supported
on $N$. Write $X'=X_{c|_N}(N)$.
\begin{enumerate}
\item[\textup{(a)}] If $p\in X'$ is smooth with stabilizer $B\subset G/N$,
then $T_pX'/B$ admits a projective symplectic resolution.
\item[\textup{(b)}] The open subset of $X'$ on which $G/N$ acts freely
admits a projective symplectic resolution.
\item[\textup{(c)}] If the action of $G/N$ lifts to a projective symplectic
resolution $Y$ of $V/N$, then $T_yY/B$ admits a projective symplectic
resolution for every $y\in Y$ with stabilizer $B\subset G/N$.
\end{enumerate}
\end{prop}
\begin{proof}
By Lemma~\ref{deform} there is a projective symplectic resolution of
$X'/(G/N)$. At the image of $p$ the completed local ring is the
$B$-invariant subring of the completed local ring at $p$. Average a
linear section of $\mathfrak m_p\to\mathfrak m_p/\mathfrak m_p^2$
over $B$. Its image is an equivariant system of parameters since $p$
is smooth. This identifies the completed local ring at $p$ with
the completed symmetric algebra on $T_p^*X'$. The resolution completed
along this fibre is thus a smooth formal projective crepant resolution
of the completed tangent quotient. Kaledin's algebraization theorem,
applied as in \cite[proof of Proposition~2.3]{BS}, gives (a).

The free locus is the inverse image of an open subset of the quotient
over which the quotient map is finite \'etale. Restricting the resolution
to that open subset and pulling it back gives (b). Smoothness of the
source and nondegeneracy of the form are preserved under this \'etale
base change, even over singular points of $X'$.

For (c), both $G$ and $N$ are generated by symplectic reflections by
\cite{Ver}, applied to the two given resolutions. The result follows
from \cite[Proposition~2.3]{BS} for the lifted action on $Y$.
\end{proof}

\section{Rotation axes on the dihedral deformation}\label{axes}
Write $U=\C^2$ with its determinant form. Let $T,O,I$ denote respectively the binary tetrahedral, octahedral and icosahedral groups in $\SL(U)$. Write $\mu_d$ for the scalar $d$th roots of unity and $\zeta_d=\exp(2\pi\mathrm i/d)$. In the first three rows of the table $G=E(\mu_d K)$ for $K=T,O,I$. The extension $E$ acts on $U\oplus U^*$ by the given action and its contragredient, together with the interchange of the summands using the determinant identification. In tensor notation this is $U\otimes W$, where $W$ has a hyperbolic symmetric form with isotropic basis $w_+,w_-$. The interchange $s$ interchanges $w_+,w_-$. The scalar $z$ acts on $W$ as $\operatorname{diag}(z,z^{-1})$.

Thus the dihedral group $D(d)$ of order $2d$ generated on $W$ by $s$ and $\operatorname{diag}(\zeta_d,\zeta_d^{-1})$ is normal, and the quotient acts through $K/\{\pm1\}$, respectively $A_4,S_4,A_5$. For $OT_d$, use $\mu_d T$ together with the coset $\zeta_{2d}\mu_d(O\smallsetminus T)$ in $\GL(U)$. The quotient is $S_4$, and an odd permutation has in addition the half-step rotation on $W$ with eigenvalues $\zeta_{2d}^{\pm1}$. These descriptions follow equally from \cite[\S\S2--3]{BST}.

Choose the same nonzero parameter $a$ on all dihedral reflections and zero elsewhere. Use the coordinates $q,Q,h,a_0,\ldots,a_d$ of Bonnaf\'e \cite[Theorem 2.9 and \S3]{Bonnafe}, with $h$ the Euler coordinate. The first three form the coadjoint representation of $\SL(U)$ and the others a binary form of degree $d$. The half-step fixes $q,Q,h$ and negates all $a_i$. In these coordinates the equations are
\begin{align*}
 h a_i&=q a_{i+1}+Q a_{i-1} &&(1\le i<d),\\
 a_{i-1}a_{j+1}-a_i a_j
 &= (h^2-4qQ-d^2a^2)q^{d-j-1}Q^{i-1}\Psi_{j-i} &&(1\le i\le j<d),
\end{align*}
where $\Psi_0=1$, $\Psi_1=h$ and $\Psi_{l+1}=h\Psi_l-qQ\Psi_{l-1}$ for $l\ge1$.

\begin{prop}\label{axis}
In the untwisted cases a resolution requires $12\mid d$, $24\mid d$ and $60\mid d$ for $T,O,I$, respectively. None of the three twisted cases admits a resolution.
\end{prop}
\begin{proof}
The point $p=(0,0,d\,a,0,\ldots,0)$ satisfies the equations. Their first differentials kill $\mathrm d a_i$ for $0<i<d$ and, by the pair $(1,d-1)$, kill $\mathrm d h$ since $\Psi_{d-2}(h,0,0)=h^{d-2}$. The four remaining tangent coordinates are $q,Q,a_0,a_d$. The variety has dimension four, so $p$ is smooth. Its coadjoint value is regular semisimple. Its stabilizer in $\operatorname{PSL}(U)$ is the diagonal torus.

Move $p$ by $\SL(U)$ so its stabilizing torus corresponds to a chosen rotation axis of the polyhedron. Its finite stabilizer is the rotation group of that axis, cyclic of order $m$. For a generator write $\xi$ for the primitive $m$th root given by the square of a binary eigenvalue. The four tangent eigenvalues are
\[
       \xi,\quad \xi^{-1},\quad \epsilon\xi^{d/2},\quad \epsilon\xi^{-d/2},
\]
where $\epsilon=1$ except in the twisted case, when it is the sign of the permutation. The half-step commutes with the change of axis. If $\epsilon\xi^{d/2}\ne1$, all reflections of this stabilizer belong to the proper kernel of the character with value $\epsilon\xi^{-d/2}$. This contradicts Proposition~\ref{localtests}(a) and Verbitsky's criterion \cite{Ver}.

In the ordinary cases the axis orders are $(2,3,3),(2,3,4),(2,3,5)$, whence the divisibilities. For $OT_4,OT_{12}$ take a transposition axis of order two. For $OT_6$ take a four-cycle axis. In each case the last character is nontrivial.
\end{proof}

\section{Two fixed points for a reflection subgroup}\label{fixed}
For $K=T,O,I$ put $L=12,24,60$, respectively. We are left with $L\mid d$. The subgroup $N=\mu_LK$ of $G=E(\mu_dK)$ is normal. On $U$ these are the two-dimensional complex reflection groups $G_7,G_{11},G_{19}$, respectively \cite[Table~1]{BST}. Each has order $L^2$ and both invariant degrees are $L$, since the scalar subgroup forces each degree to be a multiple of $L$ and their product is the order. The quotient is generated by the scalar group $\mu_d/\mu_L$ and the involution induced by $s$.

Write $\mathbb T=\C^\times$ for the torus scaling $U$ and $U^*$ inversely. It acts on the deformations $X_c(N)$. We shall use the parametrization of its fixed points by blocks of the restricted rational Cherednik algebra \cite[\S5.A]{BT}. Here $\Irr N$ denotes the set of isomorphism classes of simple complex $N$-modules. The restricted algebra $\overline{H}$ is the quotient of $H_{0,c}(N)$ by the ideal generated by positive-degree invariants in each of the two polynomial subalgebras. Its simple modules are indexed by $\Irr N$. A block consists of the labels with a common central point above the origin of $U^*/N\times U/N$. These points are exactly the $\mathbb T$-fixed points, since the map to that product is finite and $\mathbb T$ is connected. We recall the normalization, since the sign of the Euler element matters here.

Choose generators $x\in U$ of degree one and $y\in U^*$ of degree minus one. If $h$ is a complex reflection, let $\delta_h=\det_U h$ and let $P_h$ be the projection onto its moving line along its fixed line. Use the convention
\[
 [y,x]=\sum_h c_h y(P_hx)h .
\]
For dual bases $(x_i),(y_i)$ the central Euler element and its value on a label $A\in\Irr N$ are
\[
 E=\sum_i x_i y_i+\sum_h\frac{c_h}{1-\delta_h}h,\qquad
 e_A(c)=\sum_h\frac{c_h}{1-\delta_h}\frac{\chi_A(h)}{\dim A},
\]
where $\chi_A$ is the character of $A$. Commuting $E$ with each generator gives zero. Evaluating on the generating copy of $A$ killed by $U^*$ gives the second formula. In particular labels in one block have equal Euler value. The involution $s$ sends $h$ to $h/\delta_h$ and the first sum to $-\sum_i y_ix_i$. As $(1-\delta)^{-1}+(1-\delta^{-1})^{-1}=1$, we obtain $s(E)=-E$ for $s$-invariant parameters. Thus a $\mathbb T$-fixed point of nonzero Euler value cannot be fixed by any $zs$, $z\in\mathbb T$.

\subsection{The trivial character}
Set every $c_h=1$. The trivial character has Euler value half the number of reflections, by pairing inverse elements. To prove uniqueness, group the reflections by their fixed lines. For a pointwise stabilizer of order $b$, decompose the representation under this cyclic group using powers of the determinant. For a summand of character $\delta^j$ with $1\le j<b$, the difference from the trivial value is
\[
 \sum_{\delta^b=1,\ \delta\ne1}\frac{1-\delta^j}{1-\delta}=b-j.
\]
The difference for a label is the sum of the corresponding weighted averages. Equality forces every reflection to act trivially.

The finite map $X_c(N)\to U^*/N\times U/N$ given by the two polynomial invariant rings is flat. The full algebra is free over the product of these rings by the coinvariant decomposition and the Poincar\'e--Birkhoff--Witt theorem, and the spherical corner is a direct summand.

The point above the origin with trivial label has fibre length one. The fibre ring is $e_N\overline{H}e_N$. The module $\overline{H}e_N$ has a filtration by the baby Verma modules $\Delta(A)$ induced from the labels $A$ with the negative generators acting by zero. The multiplicity of $A$ is $\dim A$, by filtering the negative coinvariant algebra by descending degree before induction and using the regular representation. In the block of the trivial character only $\Delta(\mathbf1)$ remains. Its $N$-invariants have dimension one, again by the regular representation. This computes the length in $e_N\overline{H}e_N$.

Thus the map is \'etale there and the tangent weights are $L,L,-L,-L$. If $d>L$, the residual stabilizer is exactly $\mu_d/\mu_L$. Each nonidentity element acts without fixed vectors on the tangent space. Proposition~\ref{localtests}(a) and \cite{Ver} exclude all six such entries in the table.

\subsection{The dual reflection representation}
We now have $d=L$ and $G/N=\langle s\rangle$. Let $\frc$ denote the full space of parameters for $N$, and $\frc^s$ the subspace fixed by $s$. We shall find a singular point with trivial stabilizer over a general point of $\frc^s$. We must also show that the singularity persists on a terminalization.

\begin{lem}[Size of the block]\label{nonsingleton}
Let $N$, $L$ and $\frc$ be as above. For every $c\in\frc$, the block containing $A=U^*$ has at least two
labels. The corresponding point of $X_c(N)$ is singular.
\end{lem}
\begin{proof}
The polynomial of graded multiplicities of the trivial representation in $\Delta(A)$, putting $A$ in degree zero, is $t+t^{L+1}$. The module $U$ occurs twice in the positive coinvariants. It occurs once in degree one, all its degrees are $1\bmod L$ by the centre, and the top degree is $2L-2$.

If $A$ were alone, all graded constituents would be shifts of one simple. The head of a graded baby Verma module supplies a grading on the corresponding simple. Two graded lifts differ by a shift, since any nonzero homogeneous component of an ungraded isomorphism is again an isomorphism by simplicity. Since simples have dimension at most $|N|$ by \cite{EG} and $\dim\Delta(A)=2|N|$, there would be at least two constituents. Their common simple module has nonzero invariants, because $\dim\Delta(A)^N=2$ and taking invariants is exact. There must therefore be exactly two constituents, each with a one-dimensional space of invariants.

The shifts differ by $L$ by the graded multiplicity polynomial. Hence $1+t^L$ would divide $2(1+t+\cdots+t^{L-1})^2$. Evaluation at a primitive $2L$th root contradicts this. The nonsingleton block gives a singular point by the Azumaya criterion of \cite[Theorem 1.7 and \S16]{EG}.
\end{proof}

\begin{lem}[Uniqueness of the Euler value]\label{two}
At a general $c_0\in\frc^s$ the value $e_A(c_0)$ is nonzero and
exactly one torus fixed point has this value. Every label attaining
it has Euler form $e_A$ on all of $\frc$. The same uniqueness of the
fixed point holds for general $c\in\frc$.
\end{lem}
\begin{proof}
Write a label as $\tau[k]$, where $\tau\in\Irr K$, scalars $z\in\mu_L$ act by $z^k$, and $\tau(-1)=(-1)^k\operatorname{id}$. Suppose $u\in K$ has eigenvalues $z,z^{-1}$, with $z=\exp(\mathrm i\theta)$, $z^2\ne1$. The reflections $zu,z^{-1}u$ are interchanged by $s$. On this pair the coefficient in the restricted Euler form, up to the common class size, is
\[
    -\frac{\chi_\tau(u)}{\dim\tau}\frac{\sin((k-1)\theta)}{\sin\theta}.
\]
If the classes coincide take half this expression. The classes are parametrized by the $K$-classes and the scalar, modulo $(z,u)\sim(-z,-u)$. The resulting orbits of classes have independent parameters. For $A$ take the natural binary representation $\tau_0$ and $k=-1$. The contribution at $\theta=\pi/3$ is nonzero.

Two labels with different Euler forms on $\frc$ may have the same
restriction to $\frc^s$, so we compare the characters class by class.
At $\pi/3$ a competing label must have normalized trace $\pm1/2$,
by the possible sines at multiples of $\pi/3$. The following table
lists the further tests. Write $\tau_0'$ for the sign twist in type $O$
and $\tau_0^\sigma$ for the other binary doublet in type $I$.

\begin{center}\small
\begin{tabular}{@{}cp{.41\linewidth}p{.43\linewidth}@{}}
\toprule
$K$ & Test at $\pi/3$ & Further restrictions \\
\midrule
$T$ & The degree-three character vanishes. Linear characters have
modulus one, and the nontrivial cubic twists of $\tau_0$ have nonreal trace.
& Only $\tau_0$ remains, with $k\equiv-1\pmod 6$. \\
\addlinespace
$O$ & The two degree-three characters vanish. Besides $\tau_0,\tau_0'$,
the ordinary doublet can have normalized trace $-1/2$.
& At $\pi/4$ the ordinary doublet and $\Sym^3 \tau_0$ vanish. The two
binary doublets require $k\equiv-1\pmod 6$ and respectively
$k\equiv-1,3\pmod 8$. \\
\addlinespace
$I$ & The trace is integral by inverse conjugacy and $u^3=-1$.
This rules out odd dimensions. The degree-four traces are $\pm1$,
and the degree-six trace is zero.
& At $\pi/5$ the traces of $\tau_0,\tau_0^\sigma$ are $2\cos(\pi/5)$ and
$2\cos(3\pi/5)$. Only $\tau_0$ can attain the required modulus.
It requires $k\equiv-1$ modulo both $6$ and $10$.\\
\bottomrule
\end{tabular}
\end{center}

For the last comparison, $|\sin(2\pi/5)|$ already maximizes the
absolute sine at multiples of $\pi/5$. The congruences use the parity
of $k$, which is odd for the binary doublets.
The small character lists follow from the ordinary characters of $A_4,S_4,A_5$ and the binary trace $x$. For $O$ the third symmetric power has character $x^3-2x$. For $I$ the two doublets are Galois conjugate over $\Q(\sqrt5)$, and the other negative-central characters are the third and fifth symmetric powers of $\tau_0$. Their norms can be checked using $\sin((j+1)\theta)/\sin\theta$ for $\Sym^j \tau_0$. The trace values $\pm2,0,\pm1,\pm2\cos(\pi/5),\pm2\cos(3\pi/5)$ have respectively $1,30,20,12,12$ occurrences per value. The four negative-central degrees have sum of squares 60, exhausting that part of the character table.

For example the required congruences for $O$ give $k=23$ for $\tau_0$ and $k=11$ for its sign twist, modulo $24$. The complete list of possible coincidences after restriction to $\frc^s$ is
\[
\begin{array}{c|cc}
K&A&\text{other possible label}\\ \hline
T&\tau_0[11]&\tau_0[5]\\
O&\tau_0[23]&(\tau_0\otimes\operatorname{sgn})[11]\\
I&\tau_0[59]&\tau_0[29].
\end{array}
\]
Here $\operatorname{sgn}$ is inflated from $S_4$. There are therefore at most two labels at this value at $c_0$ in each case. In the full space $\frc$ Lemma~\ref{nonsingleton} forces a second label with identically the same Euler form, since finitely many proper linear subspaces cannot cover $\frc$. At $c_0$ and at a general point of $\frc$ these two labels must lie together and no others can occur. Each such block determines exactly one fixed point.
\end{proof}

\section{Persistence on the terminalization}\label{terminal}
A normal variety is $\Q$-factorial if each Weil divisor has a positive Cartier multiple. A terminalization here means a projective crepant birational map with $\Q$-factorial terminal source. Take such a map for $V/N$, which exists by \cite[\S2]{BSTarr}. Over the full space $\frc$ use the diagram of its graded Poisson deformation
\[
     \YY \xrightarrow{\rho}\XX,\qquad
     \nu:\YY\longrightarrow\frc,\qquad
     \rho_c:Y_c\longrightarrow X_c(N).
\]
Here $\XX$ is the affine family pulled back to $\frc$, and the last arrow denotes a fibre of the first. We use \cite[\S2, (3), Theorem 3.3]{BSTarr} and \cite[Theorem 5.5]{Nam}. In particular, $\rho$ is projective, an isomorphism at general parameter, and equivariant for the contracting dilation of the affine family, which acts on $\frc$ by weight two. The dilation differs from $\mathbb T$, which fixes the base.

\begin{lem}[Birationality of the fibres]\label{terminallemma}
Each $Y_c$ is normal, integral and terminal. For every $c$ the map
$\rho_c$ is birational.
\end{lem}
\begin{proof}
The fibres of $\XX$ are normal and integral, by the filtered algebra description with associated graded $\C[V]^N$. The total space $\XX$ is normal by flatness. For any point of $\YY$, the dilation orbit of its image in $\XX$ extends to parameter zero. Properness lifts this limit to $Y_0$. In particular, a closed dilation-stable subset of $\YY$ missing $Y_0$ is empty.

Near each point of $Y_0$ the map $\nu$ is analytically a product by \cite[Theorem~5.5(b)]{Nam}, as explained in \cite[Remark~10]{Nam2}. A nonzero dilation moves the given point into such a product neighbourhood and identifies its fibre germ with the corresponding germ there. Thus all fibre germs are normal and terminal. Flatness and the normality of the base now give normality of $\YY$ as well.

The proper birational map $\rho$ has connected fibres by normality. It follows that each $Y_c$ is connected, hence irreducible. Near a point of the central target with zero-dimensional fibre the total map is finite and therefore an isomorphism. The isomorphism locus on the target has open image in $\frc$ by flatness. This image contains zero and is dilation-stable, hence is the entire base. This proves fibrewise birationality.
\end{proof}

\begin{lem}[Lifting the torus action]\label{toruslift}
The action of $\mathbb T$ on $\XX$ lifts uniquely to $\YY$, acts trivially
on the base and commutes with dilation.
\end{lem}
\begin{proof}
The total map is small, meaning that it contracts no divisor. In fact an exceptional divisor could only lie over a divisor in $\frc$ by dimension and generic isomorphism. Over a general parameter of that divisor it would contain the whole fibre of $\YY$, contradicting Lemma~\ref{terminallemma}. For a relatively ample Cartier divisor $\mathcal A$ put $D=\rho_*\mathcal A$. Smallness and normality give
\[
       \YY=\Proj_{\XX}\bigoplus_{l\ge0}\OO_{\XX}(lD).
\]
The pullbacks of $D$ by the action and the projection from $\mathbb T\times\XX$ are linearly equivalent. Product with a split one-dimensional torus preserves the class group, and restriction at 1 gives the same class. Multiplication by powers of a rational function gives the lift on relative Proj. The action law, uniqueness and compatibility with dilation follow on the dense open set where $\rho$ is an isomorphism, then everywhere by separatedness.
\end{proof}

\begin{lem}[Fixed sections]\label{fixedsections}
For the action of Lemma~\ref{toruslift}, every $\mathbb T$-fixed point of
$Y_c$ extends locally analytically to a section of $\nu$ consisting
of $\mathbb T$-fixed points.
\end{lem}
\begin{proof}
From now on we use the assumption that the fibres have dimension four. Write $\Sigma$ for the reduced nonsmooth locus of $\nu$. The central fibre is a terminal symplectic fourfold, so its singularities are isolated. At each of them, say $y$, the formal product formula is
\[
 \widehat{\OO}_{\YY,y}\simeq
 \widehat{\OO}_{Y_0,y}\widehat\otimes_{\C}\widehat{\OO}_{\frc,0}
\]
over the completed base. The fourth Fitting ideal of the relative differentials cuts out the nonsmooth locus. After completion it is extended from the singularity of the first factor, using continuous differentials. Excellence permits reduction after completion, so $\Sigma\to\frc$ is \'etale at $y$. Its non-\'etale locus is closed and dilation-stable, and hence empty. Both $\Sigma$ and its complement are smooth over $\frc$. On either stratum the torus fixed locus is smooth, and the differential to the base remains surjective by exactness of taking invariants. The analytic submersion theorem gives a section through any fixed point on its own stratum.
\end{proof}

\Needspace{6\baselineskip}
\begin{lem}[Divisors on special fibres]\label{qfactorial}
Every fibre $Y_c$ is algebraically $\Q$-factorial.
\end{lem}
\begin{proof}
The local product description used in Lemma~\ref{terminallemma} is analytic. To extend algebraic divisors, we use a one-dimensional base. Restrict the family to $t\mapsto t^2c$ and denote the resulting fivefold by $Z$. Over $t\ne0$ it is the product of $Y_c$ and $\C^\times$ by dilation. The total space is normal and Cohen--Macaulay by flatness and the corresponding fibre properties. Extend a prime divisor on $Y_c$ by closing its product with $\C^\times$ in $Z$. Call the result $D'$. Along the smooth locus of $Y_0$ the total space is regular.

At a singular point $y$ of $Y_0$ put $A'=\OO_{Z,y}$, $U'=\Spec A'\setminus\{y\}$ and $U'_0=U'\cap V(t)$. The restriction of $D'$ to $U'_0$ makes sense since it is Cartier nearby and horizontal. Some positive multiple is principal there by $\Q$-factoriality of $Y_0$, extending the restricted divisor across the omitted point. Let $M$ be the rank-one reflexive module associated to this multiple on $\Spec A'$. Then on $U'$ we have
\[
 0\longrightarrow\widetilde M\xrightarrow{\,t\,}\widetilde M
              \longrightarrow\OO_{U'_0}\longrightarrow0.
\]
In fact $M$ is invertible near $U'_0$ and $t$ is a unit elsewhere.
The module $H^1(U',\widetilde M)=H^2_y(M)$ has finite length. By local duality it suffices that $\operatorname{Ext}^3_{A'}(M,\omega_{A'})$ be supported at $y$, where $\omega_{A'}$ is a canonical module. At any other prime the local dimension $e$ is at most four, and reflexivity gives depth at least $\min(2,e)$, so the difference between dimension and depth is at most two. Local duality at that prime gives vanishing of the third Ext, as required. 

The central fibre is Cohen--Macaulay of dimension four, so $H^1(U'_0,\OO)=0$ and $H^0(U'_0,\OO)=A'/tA'$. The long exact sequence shows that multiplication by $t$ on $H^1(U',\widetilde M)$ is surjective. By Nakayama's lemma this finite length module vanishes. By reflexivity $H^0(U',\widetilde M)=M$. The first three terms in the same long exact sequence now give $M/tM\simeq A'/tA'$. By Nakayama's lemma $M$ is cyclic, hence free since it is torsion free of rank one. There are only finitely many singular points on $Y_0$. A common positive multiple of $D'$ is thus Cartier along $Y_0$. Its non-Cartier locus is closed and dilation-stable and misses $Y_0$, so it is empty. Restriction at $t=1$ proves the assertion.
\end{proof}

\begin{prop}\label{finalN}
The three groups $E(\mu_L K)$ do not admit a projective symplectic resolution of their linear quotients.
\end{prop}
\begin{proof}
Let $p$ be the point over $c_0$ from Lemma~\ref{two}. The projective fibre $\rho_{c_0}^{-1}(p)$ has at most one $\mathbb T$-fixed point. Otherwise take sections from two distinct fixed points in disjoint analytic neighbourhoods using Lemma~\ref{fixedsections}. The Euler values of their images are continuous and lie among finitely many linear forms. The only forms agreeing at $c_0$ with $e_A$ are identically $e_A$, by Lemma~\ref{two}. At nearby general parameter both sections must therefore map to the unique fixed point of that value, contradicting generic isomorphism.

A positive-dimensional projective fibre with trivial action would have infinitely many fixed points. For a nontrivial orbit, an equivariant projective embedding of the fibre gives distinct limits at zero and infinity, read from the lowest and highest nonzero weight components. To construct this embedding, take an ample line bundle on the normal quasi-projective variety $Y_{c_0}$. Its pullbacks by the action and projection are isomorphic by the class group argument of Lemma~\ref{toruslift}. Normalize the isomorphism to be the identity at $1$. The obstruction to the cocycle identity is a unit on $\mathbb T^2\times Y_{c_0}$ restricting to one on both coordinate axes through $(1,1)$. A Laurent polynomial unit is a monomial times a unit from $Y_{c_0}$, so this obstruction is one. On the reduced projective fibre a sufficiently high power now gives the equivariant embedding. Thus the fibre is finite and $\rho_{c_0}$ is an isomorphism near $p$ by normality.

By Lemmas~\ref{nonsingleton}, \ref{terminallemma} and~\ref{qfactorial},
$p$ is a singular $\Q$-factorial terminal point. There can be no projective crepant resolution over any Zariski neighbourhood of $p$. Such a map would be small by terminality. A relatively ample divisor would then have a positive multiple pulled back from the target, by pushing down and using $\Q$-factoriality. This contradicts positivity on a contracted curve. Since $s(p)\ne p$, Proposition~\ref{localtests}(b) would give such a resolution over the free locus, a contradiction.
\end{proof}
\section{Six primitive actions in dimension four}\label{spin}
We use the double cover of the five-dimensional special orthogonal group to distinguish the six remaining actions. By the classification in \cite[Theorem 2.1 and Table 1]{Thiel} there are six complex primitive symplectic reflection groups on a four-dimensional space. It suffices to exhibit six such groups of distinct orders. Primitivity here excludes any nontrivial direct sum decomposition into subspaces permuted by the group.

In this section and the next two, let $V$ be the four-dimensional symplectic space. Write $W_5=\bigwedge^2_0 V$ for the five-dimensional kernel of contraction by the symplectic form. Its wedge pairing identifies $\Sp(V)$ with $\Spin(W_5)$, with covering $\pi:\Sp(V)\to\SO(W_5)$ and kernel $\{\pm1\}$. For spectrum $1,e^{\pm\mathrm i\alpha},e^{\pm\mathrm i\beta}$ on $W_5$ the eigenvalues of a lift on $V$ are
\[
         \exp\big(\mathrm i(\pm\alpha\pm\beta)/2\big)
\]
with independent signs, up to simultaneous negation. This follows by taking exterior squares. In particular the image of a symplectic reflection has spectrum $1,z,z,z^{-1},z^{-1}$ with $z\ne1$.

\subsection{The permutation groups}
Use the five-dimensional standard representation of $S_6$ tensored by the sign character. Its determinant is one. Restrict it to $A_6$ and to the subgroup $A_5=\operatorname{PSL}_2(\mathbb F_5)$ acting on the six points of the projective line. The three inverse images in $\Sp(V)$ have orders $1440,720,120$.

A product of two disjoint three-cycles has a lift of order three that is a symplectic reflection. The elements of order three of the indicated $A_5$ have no fixed point since a point stabilizer has order ten. Simplicity shows that these reflections generate groups surjecting onto the two alternating groups. A lift of a double transposition squares to $-1$, so both generated groups contain the kernel. Adjoining a lift of a transposition suffices for $S_6$, and both lifts are reflections.

The double transitivity of $A_5$ makes $W_5$ irreducible on restriction. As
\[
 \End V=\C\oplus W_5\oplus\bigwedge^2 W_5,\qquad
 \bigwedge^2 W_5\simeq \mathfrak{so}(W_5)\simeq\mathfrak{sp}(V)\simeq\Sym^2 V,
\]
only the scalar summand has invariants. The only invariant bilinear form on $W_5$ up to scale is symmetric. Thus $V$ is irreducible. A system of imprimitivity would give a permutation action of $A_5$ on at most four letters, since the kernel acts by scalars. Such an action is trivial, contrary to irreducibility on the inverse image of $A_5$.

The numbers of conjugacy classes of symplectic reflections, in order of increasing group order, are $1,1,2$. To see this, the other nonidentity even cycle types $(2,2),(3),(4,2),(5)$ and the other odd types $(2,2,2),(3,2),(4),(6)$ fail the spectral test on $W_5$. The double three-cycles form one class in $A_6$, and the elements of order three form one class in $A_5$. Only their order-three lifts qualify. In the largest group the two lifts of a transposition are conjugate. The lifts of two disjoint transpositions are involutions whose product squares to $-1$, so they anticommute.

\subsection{Signed permutations}
Choose an orthonormal basis of $W_5$. In the signed permutation group of determinant one restrict the permutation to the dihedral symmetry group $D(5)$ of a pentagon, to $A_5$, or to $S_5$. The inverse images have orders $320,1920,3840$. In each, let $S$ be the inverse image of the group of diagonal signs of determinant one.

For $1\le i\le5$ let $r_i$ lift the sign change fixing just the $i$th coordinate and negating the other four. These elements are reflections and satisfy $r_i^2=1$ and $r_i r_j=-r_jr_i$ for $i\ne j$. The product $r_i r_j$ lifts a sign change in two coordinates. They generate $S$ since their images generate the even signs and the kernel lies in the group they generate. The first two generate $D_8$. The elements $r_1r_2r_3,r_1r_2r_4$ generate a commuting copy of $Q_8$, with intersection the common centre. This gives the central product in Theorem~\ref{classification}. The five diagonal characters on $W_5$ are distinct and nontrivial. Applying the decomposition of $\End V$ again gives irreducibility on $S$, hence the indicated tensor product representation.

A double transposition, given sign product $-1$ on each exchanged pair and sign $+1$ on the remaining coordinate, has spectrum $1,\mathrm i,-\mathrm i,\mathrm i,-\mathrm i$. One lift is a reflection of order four. Double transpositions generate both $D(5)$ and $A_5$. For $S_5$ adjoin the negative of a transposition, which also lifts to a reflection. An order-five lift of a five-cycle would have to fix every block of a decomposition into at most four subspaces. Its action on $S/Z(S)$ has no nonzero fixed vector, since the only constant even sign vector in five coordinates is trivial. Its commutators with $S$ thus generate $S$ modulo the centre. The centre acts by scalars, so $S$ would preserve each block, contradicting irreducibility.

\section{Three coefficients of the invariant Hilbert series}\label{coeff}
In dimension four a small number of reflection classes places strong restrictions on the invariant ring. For a finite subgroup $G\subset\Sp(V)$ write
\[
 h_j=\dim(\Sym^{2j} V^*)^G,\qquad
 r=\#\{\text{conjugacy classes of symplectic reflections in }G\}.
\]

\begin{prop}\label{two-coeff}
Suppose $\dim V=4$, $V$ is irreducible, and $-1\in G$. If $V/G$ admits a projective symplectic resolution, then
\[
 r\ge2,\qquad r=2\ \Longrightarrow\ h_2\ge2,\qquad
 r=3,\ h_2=0\ \Longrightarrow\ h_3\ge4.
\]
\end{prop}
\begin{proof}
Write $b_i$ for the $i$th rational Betti number. Suppose that $X\to V/G$ is a projective symplectic resolution. Scalar dilation lifts to $X$ \cite[\S2]{BSTarr}. The scalar $-1$ belongs to $G$ and acts trivially on a dense open subset of $X$, hence everywhere. Passing from a scalar $z$ to $t=z^2$, the symplectic form has weight one. The action is semiprojective, meaning here that the fixed locus is projective and every point has a limit at zero. Both assertions follow from projectivity over the contracting quotient.

At a point of a fixed component of dimension $f$, the tangent weights are paired as $k,1-k$. The zero-weight space is tangent to the component, so there are $f$ pairs $(0,1)$. Each remaining pair has a negative and a positive weight. It follows that $f\le2$ and exactly $2-f$ weights are negative. The Bia\l ynicki-Birula decomposition in the semiprojective case \cite[Theorem 1.3.7]{HRV} gives a contribution of its cohomology shifted by $2(2-f)$ to the cohomology of $X$. By the McKay correspondence \cite[Theorem 1.2]{GK}, $X$ has vanishing odd cohomology and its second Betti number is the number of conjugacy classes of reflections. There is thus exactly one fixed surface $F$, all fixed curves are projective lines, and
\[
 b+\#\{\text{fixed curve components}\}=b_2(X)=r,\qquad b=b_2(F)\ge1.
\]

Use the grading by pullback of functions and write $q$ for the indeterminate of weight one in the effective action. Since the quotient has rational singularities, the equivariant Euler characteristic of $\OO_X$ is
\[
 \operatorname{Hilb}(q)=\sum_{j\ge0}\dim(\Sym^{2j}V^*)^G q^j .
\]
For a fixed component $Z$ with normal subbundles $N_w$ of nonzero weight $w$, its contribution to this series by equivariant localization \cite{Thomason} is
\[
 \chi\left(Z,\prod_{w\ne0}\lambda_{-q^w}(N_w^*)^{-1}\right),\qquad
 \lambda_u(E)=\sum_i u^i[\bigwedge^i E].
\]
Here $\chi$ is the coherent Euler characteristic. One can localize on $X$ and then push to the affine quotient by the projective morphism. All fixed components map to the origin. Taking rational Hilbert series of graded modules over the positively graded affine ring justifies the identity without requiring $X$ to be proper over $\C$.

An isolated point has pairs $(-k,1+k),(-k',1+k')$ for positive integers $k,k'$. Its contribution is
\[
 \frac{q^{k+k'}}{(1-q^k)(1-q^{1+k})(1-q^{k'})(1-q^{1+k'})}.
\] All coefficients are nonnegative. The coefficient of $q^2$ is zero unless both integers are one, in which case the coefficients of $q^2,q^3$ are $1,2$.

For a fixed curve $C\simeq\PP^1$ the normal summands are $T^*C,L,L^*$ with weights $1,-k,1+k$ for a line bundle $L$ of degree $\delta$ and an integer $k\ge1$. The negative factor expands as $-q^k L/(1-q^k L)$. Expanding all three factors gives the contribution
\[
 -\sum_{m\ge1,\ i,j\ge0}q^{km+i+(1+k)j}
 \chi(C,L^{m-j}\otimes(TC)^{\otimes i})
 =-\sum_{m\ge1,\ i,j\ge0}q^{km+i+(1+k)j}\big((m-j)\delta+2i+1\big).
\]
For the surface $F$ the normal bundle is $T^*F$ of weight one. Its contribution is $\sum_{j\ge0}q^j\chi(F,\Sym^j TF)$. Comparison of constant terms gives $\chi(F,\OO_F)=1$. Write $c_1^2,c_2$ for the Chern numbers of $TF$. By the absence of odd cohomology and Noether's formula, $c_2=b+2$ and $c_1^2=10-b$. Riemann--Roch gives
\[
 \chi(F,\Sym^j TF)=j+1+\binom{j+2}{3}(c_1^2-c_2).
\]
For Chern roots $x,y$ of $TF$ one sums the exponentials of $ix+(j-i)y$ for $0\le i\le j$ and multiplies by $1+(x+y)/2+((x+y)^2+xy)/12$.

The contributions of all positive-dimensional components in degrees one through three are
\[
\begin{array}{c|rrr}
 & q&q^2&q^3\\ \hline
 F&10-2b&35-8b&84-20b\\
 C,\ k=1&-(\delta+1)&-(3\delta+4)&-(6\delta+10)\\
 C,\ k=2&0&-(\delta+1)&-(\delta+3)\\
 C,\ k=3&0&0&-(\delta+1).
\end{array}
\]
A curve with $k>3$ makes no contribution here. As $V$ is irreducible and symplectic, Schur's lemma gives $h_1=0$. It suffices to consider $r\le3$, so $10-2b>0$. There must be a curve with $k=1$. This rules out $r=1$. When $r=2$ we have $b=1$ and a single curve. The vanishing of $h_1$ forces $\delta=7$, whence $h_2\ge27-25=2$.

Suppose $r=3$ and $h_2=0$. If $b=2$, the unique curve has $k=1,\delta=5$, giving $h_3\ge44-40=4$. If $b=1$ there are two curves. Should both have $k=1$, the sum of their degrees would be six and $h_2\ge27-18-8=1$. Hence just one has $k=1$, with $\delta=7$. The second has $k=2$, since otherwise $h_2\ge2$. If the isolated points contribute $u$ to $h_2$, this second curve has degree $1+u$. The isolated points contribute at least $2u$ to $h_3$, so
\[
                   h_3\ge64-52-(4+u)+2u=8+u.
\]
\end{proof}

\subsection{The permutation groups}
The two smaller groups have just one reflection class, hence are excluded. For the largest, $\Sym^2 V\simeq\bigwedge^2 W_5$ is the second exterior power of the standard $S_6$ representation, since the sign twist disappears. It is the irreducible hook representation of shape $(4,1,1)$. There is at most one invariant in $\Sym^2(\Sym^2 V^*)$ by Schur's lemma. Multiplication maps this space onto $\Sym^4 V^*$ and invariants are exact in characteristic zero. This contradicts Proposition~\ref{two-coeff}.

\subsection{The signed permutation groups}
In order of increasing group order we claim
\[
 \begin{array}{r|ccc}
 |G|&320&1920&3840\\ \hline
 r&2&2&3\\
 h_2&\le1&0&0
 \end{array}
 \qquad\text{and}\qquad h_3=0\quad\text{if }|G|=3840.
\]
These values exclude the three groups by Proposition~\ref{two-coeff}.

First count the classes. A signed cycle of length $l$ and sign product $\eta$ contributes the $l$ distinct roots of $x^l=\eta$. The required spectrum $1,z,z,z^{-1},z^{-1}$ on $W_5$ rules out cycles of length at least four. A three-cycle would give primitive third or sixth roots that cannot be repeated on the last two coordinates. When $z\ne-1$ this leaves two transpositions, each of sign product $-1$, and one positive fixed coordinate. Each permutation quotient acts transitively by conjugation on its double transpositions. Conjugating by diagonal signs changes the sign assignments on the two pairs independently, using the remaining coordinate to keep determinant one. The unique reflection lifts give one class.

When $z=-1$ one may negate four coordinates or take one transposition of sign product $+1$ and three negative fixed coordinates. The latter possibility occurs only for $S_5$. Each type is a single conjugacy class downstairs. Both lifts of such an involution are reflections, and they are conjugate. Indeed, there is an even diagonal sign change commuting with the involution and negating its positive eigenline. For a transposition, negate both exchanged coordinates. For a diagonal involution, negate the fixed coordinate and any one of the other four. This reverses orientation on the four-dimensional negative eigenspace. In the Clifford algebra a product of an orthonormal basis of that space represents one lift, and reversing orientation gives the other. This proves the row for $r$.

Next write $w_{ij}=w_i\wedge w_j$ in an orthonormal basis of $W_5$. Under $\Sym^2 V^*\simeq\bigwedge^2 W_5$ the ten vectors with $i<j$ have distinct characters of order two on $S$. Indeed, two index sets give the same sign character precisely when they agree or are complementary. Therefore the invariant quadrics on $\Sym^2 V$ have a basis of orbit sums of the squares $w_{ij}^2$. The numbers of orbits on unordered pairs are $2,1,1$, respectively. At least one invariant is lost under multiplication to $\Sym^4 V^*$. The symplectic form $\omega$ on $V$ induces a nonzero symmetric pairing on $\Sym^2 V$ with value $\omega(v,w)^2$ on $v^2,w^2$, which vanishes on the diagonal $v^2,v^2$. This proves the bounds for $h_2$.

Finally suppose that the quotient is $S_5$. An $S$-invariant monomial of degree three in the $w_{ij}$ uses every index with the same parity. Since there are six occurrences and five indices all multiplicities are even. The three edges form a triangle. Interchanging two vertices negates $w_{ij}w_{jk}w_{ki}$, independently of the coordinate signs which occur to even powers. Thus no triangle can have a nonzero coefficient in an invariant. Multiplication $\Sym^3(\Sym^2 V^*)\to\Sym^6 V^*$ is surjective, hence so is the map on invariants. This gives $h_3=0$.

\begin{proof}[Proof of Theorem~\ref{classification}]
Of the 36 groups in the first four rows of the table, the axis test in Section~\ref{axes} excludes 27. For the remaining nine, the trivial label in Section~\ref{fixed} excludes the six with $d>L$, and Proposition~\ref{finalN} excludes the three with $d=L$. Section~\ref{coeff} excludes all six groups in the last two rows. The reduction and constructions in Section~\ref{intro} complete the proof.
\end{proof}

\section{A second proof for the signed permutation groups}\label{pentagon}
The three signed permutation groups can also be excluded with
Proposition~\ref{localtests}(c). This is the only place where part~(c) is used.

Let $G$ be one of the signed permutation groups of Section~\ref{spin}, lifted to $\Sp(V)$, and retain its subgroup $S$. In $\SO(W_5)$ a transformation normalizing the diagonal signs must permute the five distinct character lines. Consequently $N_{\Sp(V)}(S)/S=S_5$. In particular $G/S$ contains a five-cycle.

The description of Bellamy, Craw, Rayan, Schedler and Weiss
\cite[Theorem 1.1, Proposition 4.1, Remark 4.3 and Theorem 4.6]{BCRSW}
identifies $V/S$ with the affine hyperpolygon space $X_5(0)$. Recall the model. At the centre of a five-armed star put $\C^2$, and at each tip put $\C$. For $1\le i\le5$ the maps $a_i:\C^2\to\C$ and $b_i:\C\to\C^2$ obey
\[
      a_i b_i=0,\qquad \sum_i b_i a_i=0.
\]
Taking the affine quotient by changes of bases gives $X_5(0)$. The isomorphism intertwines the normalizer action with permutation of the arms. In fact a representative of $\sigma\in S_5$ acts on $W_5$ by $\operatorname{sgn}(\sigma)P_\sigma$, with $P_\sigma$ the permutation matrix. In $\bigwedge^2 W_5\simeq\Sym^2 V^*$ the signs cancel. The quadrics corresponding to $w_i\wedge w_j$ for the orthonormal vectors $w_i$ are therefore permuted with their ordered indices. Under the presentation in \cite[Theorem 4.6]{BCRSW} these are the determinants of the vector pairs on arms $i,j$. Passing to invariants preserves the equivariance.

Use stability weight $-5$ at the centre and $2$ at every tip, so every nonzero proper subrepresentation must have positive weight. There is no proper nonzero subdimension vector of weight zero. By \cite[Corollary 2.9]{BCRSW} the stable quotient $Y$ gives an $S_5$-equivariant projective symplectic resolution. Set all $b_i$ equal to zero and choose the $a_i$ nonzero with distinct kernels. A subrepresentation of central dimension one must contain at least four tips, hence has weight at least three. Central dimension two forces the whole representation. This proves stability.

These points form a smooth Lagrangian locus in $Y$. They parametrize five ordered distinct points of $\PP^1$ modulo projectivities, a surface obtained by fixing three of them. The symplectic form vanishes there since the reverse arrows are zero. Take the point $p$ corresponding to the fifth roots of unity, labelled in order along a five-cycle in $G/S$. A projectivity permuting the five roots preserves their circle, so preserves or reverses the cyclic order. Rotation and inversion realize both possibilities. Thus the stabilizer $B$ of $p$ in $G/S$ is cyclic of order five or dihedral of order ten.

Write $\Theta$ for the tangent plane of this locus at $p$. The direct sum of the five tangent lines on $\PP^1$ is regular under the five-cycle. To obtain $\Theta$ we divide by the projective vector fields with eigenvalues $1,\zeta_5,\zeta_5^{-1}$. The two eigenvalues left are $\zeta_5^{\pm2}$ and a reversal, if present, interchanges their lines. The Lagrangian property and semisimplicity give $T_pY\simeq \Theta\oplus \Theta^*$ as symplectic $B$-modules. In the cyclic case $B$ contains no symplectic reflection. In the dihedral case, changing the rotation generator gives the reflection representation of $I_2(5)$ and its dual. Neither quotient admits a projective symplectic resolution by Verbitsky's criterion and the classification for complex reflection groups \cite[\S1]{BST}. Proposition~\ref{localtests}(c), applied with $N=S$, now excludes $V/G$.

\par\medskip
{\small\noindent\textbf{Computational materials.} The \href{https://github.com/ContinuumCoder/Exceptional-Cases-in-Geometry-and-Representation-Theory/blob/428476da95445a7a3a45b9d9714ec4524a6e12d1/computations/02/README.md}{computational supplement on GitHub} provides supplementary checks of the list of groups and the invariant dimensions.\par
\smallskip\noindent\textbf{AI disclosure.} The author made substantial use of OpenAI's GPT-6.3 in developing the mathematical arguments and proofs, drafting and revising the manuscript, and writing and testing the code for the supplementary checks.\par
}

\end{document}